\documentclass[11pt,reqno]{amsart}
\usepackage{kiwi}
\newcommand{\kiwititle}[2]{\title[#1]{#2}\hypersetup{pdftitle={#2}}}
\newcommand{\declaration}[1]{\par\addvspace{\smallskipamount}%
  \noindent\textit{#1.}\enspace\ignorespaces}
\kiwirunningheads
\newtheorem*{mainthm}{Theorem}
\kiwititle{Testing convexity by random sections}{Testing convexity by random sections}
\kiwiauthor
\date{January 3, 2027}

\begin{document}
\begin{abstract}
Denktaş disproved the conjecture of Rademacher and Vempala that
convexity of most central sections spanned by two random points forces
a body to be close to convex. We show that the obstruction persists for
bodies with analytic boundary, even for the affine plane through three
samples or the linear span of $\lfloor\gamma n\rfloor$ samples in
dimension $n$ for any fixed $0<\gamma<1$.
We give counterexamples to a linear bound in every fixed dimension at
least five. For a family of shrinking waists we determine when the
probability of a convex section changes from near one to near zero.
\end{abstract}
\maketitle

Can convexity be tested by inspecting the entire plane spanned
by two independent points from a body? A section through a narrow
waist may reveal it immediately. The difficulty is that the samples
themselves select the plane. We construct a body for which almost
every such plane misses the directions of negative curvature,
although filling the waist would change a fixed fraction of the volume.

For a compact set $S$ of positive volume, write
$\delta(S)=\inf_D |S\triangle D|/|S|$, where $D$ ranges over convex
sets. Let $X,Y$ be independent uniform points of $S$. Rademacher and
Vempala~\cite[\S5]{RV} conjectured that, for sets with centroid at the origin,
\[
  \Pr\{S\cap\operatorname{span}(X,Y)\text{ is convex}\}>1-\varepsilon
  \quad\Longrightarrow\quad \delta(S)=O(n\varepsilon).
\]
Denktaş~\cite[Theorem~1]{Denktas} gave a negative answer. For the tube
$|t|\le 1$, $|z|^2\le 1+\lambda t^2$ with $0<\lambda\le 1/8$,
the failure probability is exponentially small and the distance tends
to $1/2$, a stronger distance bound than ours. For $m=n-1$ Denktaş bounds
the failure probability by $2(3/4)^m+2(4/5)^{(m-1)/2}$ and shows
that for $\lambda=1/8$ its $m$th root tends to $4\sqrt2/9$
\cite[Section~4]{Denktas}. It follows that the sampled-plane test
requires exponentially many trials. The deposit was registered
on 18 December 2026 at 10:37 UTC. Our example~\cite{First} was pushed
to the \texttt{dot-research} branch on GitHub at 12:36 UTC that day.

Like the tube in that paper, our examples are star bodies with a continuous positive radial
function about the origin. Part I gives an analytic boundary and
treats the affine plane through three samples as well. Part II keeps
the dimension fixed. Part III allows the number of samples to grow
linearly with dimension. Part IV locates the transition as the waist
shrinks.

\Needspace{10\baselineskip}
\section*{Part I. Two random points}
\setcounter{section}{0}
\renewcommand{\theHsection}{I.\arabic{section}}
\renewcommand{\thesection}{I.\arabic{section}}

\begin{mainthm} There are absolute constants \(c,C>0\) and, for every sufficiently large \(n\), a compact origin-symmetric star body \(T_n\subset\mathbb R^n\) with real-analytic boundary such that
\[
 \inf_{\substack{D\ \mathrm{compact}\\D\ \mathrm{convex}}}
       \frac{|T_n\triangle D|}{|T_n|}\ \ge\ \frac1{10},
 \qquad
 \Pr\{T_n\cap\operatorname{span}(X,Y)\text{ is not convex}\}
       \le C e^{-cn}, \tag{I.1}
\]
where \(X,Y\) are independent uniform-in-volume points of \(T_n\). The same distance lower bound holds if the empty set is allowed as a competitor. The distribution in (I.1) is that of the plane generated by the samples, not a Haar plane. The same exponential upper bound holds for the nonconvexity of the section by the affine plane through three independent uniform samples.
\end{mainthm}

As for Denktaş's tube~\cite{Denktas}, polynomially many independent
trials of this sampled-plane test miss the nonconvexity with high
probability. For lower bounds in the membership-query model under
Gaussian measure see Chen et al.~\cite{Chen}. Rademacher and Vempala's §4 cross-polytope-with-peaks counterexample concerns affine \emph{lines} through two sampled points. That construction does not give (I.1). At their threshold the peaks body's gauge is \(\sum_i |x_i|-2\min_i|x_i|\), with a downward cusp across a transverse coordinate-zero crossing on a generic central plane. Blais and Bommireddi~\cite[Theorems~1.1 and~1.2]{BB} use a double
truncated cone to exhibit bodies $1/8$-far from convex for which
a random segment, or even the convex hull of $2^{cn}$ samples,
lies in the body with exponentially high probability. Our examples
share the idea of a narrow waist. Here the assertion concerns the
entire section.

\section{An analytic hourglass and its central plane sections}

Put \(\alpha=3/5\) and
\[
 g(z,y)=\sqrt{z^2+|y|^2}-\frac{\alpha z^2}{\sqrt{z^2+|y|^2}},
 \qquad T_n=\{g\le1\},
\]
where \(z=x_1\), \(y\in\mathbb R^{n-1}\) and \(g(0)=0\). This is a positive, even, degree-one homogeneous gauge, not presumed convex. The radial function is \(\rho(u)=1/(1-\alpha u_1^2)\), so \(T_n\) is compact with positive volume, origin symmetry (hence centroid zero), and analytic boundary.

For a central two-plane \(E\) write \(a=|P_E e_1|\). On its unit circle, \(t=u_1\) is a sinusoid of amplitude \(a\), so \(t''=-t\) and \(t^2+(t')^2=a^2\), with prime denoting angle derivative. The only tangential Hessian entry of a degree-one gauge on that circle is its value plus second angle derivative. Here it is
\[
 (1-\alpha t^2)+(1-\alpha t^2)''=
 1-2\alpha a^2+3\alpha t^2 .
\]
If \(a^2\le 1/(2\alpha)=5/6\), this is nonnegative everywhere. The homogeneous gauge is then convex on \(E\): on lines not through zero its Hessian is positive semidefinite, and along a line through zero it is a positive multiple of the absolute value. Thus \(T_n\cap E\) is convex. In fact the converse holds because at a point of the circle with \(t=0\) the displayed entry is negative if \(a^2>5/6\); a positive homogeneous gauge with convex unit sublevel set would be convex.

\section{The actual sampling almost never sees the waist}

The direction \(U=X/|X|\) has density proportional to \(\rho(u)^n\) against spherical measure by polar integration. With latitude \(t=U_1\), its density is proportional to
\[
 (1-t^2)^{(n-3)/2}(1-\alpha t^2)^{-n}
 =
 \left(\frac{\sqrt{1-t^2}}{1-\alpha t^2}\right)^{n-3}
 (1-\alpha t^2)^{-3},\qquad -1<t<1.
\]
The first base has precisely two maxima at \(t=\pm1/\sqrt3\): logarithmic differentiation in \(t^2\) gives the sole interior critical value \((2\alpha-1)/\alpha=1/3\), with zero limits at \(\pm1\). Its supremum on \(|t|\ge2/3\) is strictly smaller. The last weight is between two positive fixed constants. Comparing a fixed interval around a maximizer to the tail region therefore gives \(\Pr\{|t|\ge2/3\}\le C_1e^{-c_1n}\). Independently conditional on \(t\), the transverse direction \(w=y/|y|\) is uniform on \(S^{n-2}\) by rotation invariance. For independent directions \(U_i=t_i e_1+\sqrt{1-t_i^2}\,w_i\), \(i=1,2\), the probability that \(|w_1\cdot w_2|>1/10\) is \(O(e^{-c_2 n})\), by the usual spherical coordinate density (compare the integrals on \(|s|\ge1/10\) and \(|s|\le1/20\)).

On the complement of these three bad events, for any real \(b_1,b_2\) let \(R=\sum_i b_i^2(1-t_i^2)\). Cauchy–Schwarz gives
\[
 (b_1t_1+b_2t_2)^2
 \le R\sum_i\frac{t_i^2}{1-t_i^2}\le\tfrac85 R ,
\]
while \(|\sum_i b_i\sqrt{1-t_i^2}\,w_i|^2\ge(9/10)R\) by the two-by-two Gram matrix. Therefore for \(E=\operatorname{span}(U_1,U_2)\),
\[
 |P_E e_1|^2
 =\sup_{0\ne u\in E}\frac{|u\cdot e_1|^2}{|u|^2}
 \le\frac{8/5}{8/5+9/10}=\frac{16}{25}<\frac56 .
\]
The plane agrees with that spanned by \(X,Y\); collinearity is a null event. Section~I.1 now gives the probability bound. For three independent samples use the event that all three latitudes satisfy \(|t_i|\le2/3\) and all three transverse scalar products have magnitude at most \(1/10\), again with exponentially small complement. In the same weighted Cauchy–Schwarz estimate the factor is now \(12/5\), and the transverse Gram quadratic form is at least \((4/5)R\) by the off-diagonal row sums. Thus the projection onto their linear span has squared length at most \((12/5)/(12/5+4/5)=3/4<5/6\). The gauge Hessian argument in Section~I.1 holds on any subspace with that projection bound, since every two-plane in it has the bound. The affine plane of the samples is inside this convex linear section, so its section is convex too.

\section{Fixed relative volume distance from every convex body}

At fixed height \(z\) the slice is a transverse Euclidean ball: writing \(q=\sqrt{z^2+|y|^2}\), the gauge condition is \(q^2-q-\alpha z^2\le0\). The radius \(R(z)\) for \(|z|\le(1-\alpha)^{-1}=5/2\) is given by
\[
 R(z)^2=\frac{1+\sqrt{1+4\alpha z^2}}{2}-(1-\alpha)z^2 .
\]
Outside this height range the slice is empty. The radius has exactly two strict global maxima at \(z=\pm z_*=\pm5/(4\sqrt3)\), as follows from differentiating \(R(z)^2\) with respect to \(z^2\). Put \(\eta=z_*/10\) and \(I_\pm=[\pm z_*-\eta,\pm z_*+\eta]\). Since section volumes are \(\kappa_{n-1}R(z)^{n-1}\) and these two peaks are isolated, the relative volume outside \(I_+\cup I_-\) is exponentially small: bound the outside by a strictly smaller radius than on fixed small subintervals of the two peaks. In particular for all large \(n\) each band has at least \(|T_n|/3\) volume. The central band \(J=[-z_*/2,z_*/2]\) has exponentially small relative volume, and in particular at most \(|T_n|/3\). The factor \(\kappa_{n-1}\) cancels from all these relative statements.

Suppose that a compact convex body \(D\) has \(|D\triangle T_n|\le |T_n|/10\). It has at least \(7|T_n|/30\) of its volume in each peak band. By Fubini, choose \(z_\pm\in I_\pm\) with \(|D_{z_\pm}|_{n-1}\ge 7|T_n|/(60\eta)\). Here \(D_z\) is the transverse height slice. Convexity and Brunn–Minkowski in dimension \(n-1\) imply the same lower bound for every slice between \(z_-\) and \(z_+\), hence throughout \(J\). It follows that \(D\) has at least \(z_*\cdot7|T_n|/(60\eta)=7|T_n|/6\) volume in \(J\). The bound for \(T_n\) there makes \(|D\setminus T_n|\ge5|T_n|/6\), a contradiction. A lower-dimensional convex competitor has zero volume and cannot improve the claimed bound. This proves (I.1).

\Needspace{10\baselineskip}
\section*{Part II. A counterexample in each fixed dimension at least five}
\setcounter{section}{0}
\renewcommand{\theHsection}{II.\arabic{section}}
\renewcommand{\thesection}{II.\arabic{section}}

\begin{mainthm} For every fixed \(n\ge5\) and all small \(s>0\) there is an origin-symmetric compact star body \(S_s\subset\mathbb R^n\) whose relative distance from every convex set is at least \(c_n s\), while its sampled central two-plane fails convexity with probability at most \(C_n s^{(n-2)/2}\).
\end{mainthm}

Since $(n-2)/2>1$, even a dimension-dependent constant cannot
give a linear bound. The argument leaves dimensions three and four
open. These examples have Lipschitz radial functions. Their squared
slice radii satisfy $R_s(z)^2=1+2sz^2+O(s^2)$ uniformly for $|z|\le1$,
so to first order in $s$ the body is Denktaş's tube with $\lambda=2s$.
The fixed-dimension limit is not treated in~\cite{Denktas}.

\section{A shallow waist costs linear volume}

In axial coordinates \((z,y)\in\mathbb R\times\mathbb R^{n-1}\) put
\[
 S_s=\{(z,y):|z|\le1,\ |y|\le R_s(z)\},
 \qquad R_s(z)=\frac{1+\sqrt{1+4s z^2}}2 .
\]
It lies between the Euclidean unit ball and the Euclidean ball of radius two for small \(s\). Its positive degree-one gauge is described below, giving the star body property. For fixed \(n\), uniformly on \([-1,1]\),
\[
 |(S_s)_z|_{n-1}=V_0\big(1+(n-1)s z^2+O_n(s^2)\big),\qquad
 V_0=|B_2^{n-1}|.
\]
So on each \(I_+=[3/4,1]\) and \(I_-=[-1,-3/4]\) the slice volume is at least \(V_0[1+(n-1)s/2]\) for small \(s\), while on \(J=[-1/4,1/4]\) it is at most \(V_0[1+(n-1)s/8]\).

If a compact convex \(D\) satisfied \(|D\triangle S_s|< V_0(n-1)s/32\), the mean of its slice volumes on each \(I_\pm\) would exceed \(V_0[1+3(n-1)s/8]\) (divide the allowed loss by interval length \(1/4\)). Pick a slice in each interval exceeding this bound. The Brunn–Minkowski inequality implies that every slice between them, hence every slice in \(J\), reaches the same bound. The excess of \(D\) over \(S_s\) there is at least \(V_0(n-1)s/8\), a contradiction. This argument does not presume rotational symmetry of \(D\). The volume of \(S_s\) stays between positive fixed bounds, proving the relative lower estimate (and the empty or lower-dimensional competitor is no better). An unbounded full-dimensional convex competitor has infinite volume; any bounded full-dimensional convex competitor has null boundary and may be replaced by its compact closure.

\section{The thin exceptional set of planes}

Away from the axis the gauge is
\[
 g_s(z,y)=\max\{|z|,\ |y|-s z^2/|y|\},
\]
extended by \(g_s(z,0)=|z|\). Indeed its unit sublevel set is exactly \(S_s\), by solving the quadratic in \(|y|\); this formula is positive and degree-one homogeneous. It is continuous and even, Lipschitz on the sphere as is also seen from the cutoff representation below.

If \(t=z/|(z,y)|\) on the unit sphere, the second term is active only where \(|t|\le1/\sqrt 2\): outside that region \(\sqrt{1-t^2}\le |t|\) already. Choose a smooth even cutoff \(0\le\chi\le1\), equal to one on \(|t|\le 1/\sqrt2\) and zero for \(|t|\ge9/10\). Then the gauge on the sphere is exactly the maximum of \(|t|\) and
\[
 f_s(t)=\sqrt{1-t^2}-s\chi(t)t^2/\sqrt{1-t^2}.
\]
Indeed the modified second term remains no larger than \(\sqrt{1-t^2}\) wherever the cutoff could change it, and thus still inactive there. Its perturbation is smooth everywhere in \(t\) including near the poles, with fixed bounded first two derivatives after division by \(s\).

For a two-plane \(E\), put \(a=|P_E e_1|\), and let \(t=t(\theta)\) on its unit circle. If \(a<1\), the radius-of-curvature expression (value plus second angular derivative) of \(\sqrt{1-t^2}\) is
\[
 \frac{1-a^2}{(1-t^2)^{3/2}}\ge1-a^2 ,
\]
using \(t''=-t\) and \(t^2+(t')^2=a^2\). Since \(|t|,|t'|,|t''|\le1\), the perturbation changes this expression by at most \(Cs\), with \(C\) absolute. For \(1-a^2\ge Cs\), the positively homogeneous extension of the second term is convex on \(E\): it is even, positive off zero on this plane for sufficiently small \(s\), and its tangent Hessian away from zero is nonnegative. The absolute axial linear function is convex, so their maximum is convex, and the section is convex as claimed.

The direction of each uniform point of \(S_s\) has density \(\rho^n/\mathbb E\rho^n\) against uniform sphere probability, with \(1\le\rho\le2\). The pair density is therefore bounded by \(4^n\), uniformly in \(s\). For a pair of independent uniform directions their span is Haar on the Grassmannian and \(a^2\) has the \(\mathrm{Beta}(1,(n-2)/2)\) law: rotate the plane to the first two coordinate axes and use the ratio of the first two squared Gaussian coordinates to the sum of all \(n\). Thus the Haar probability \(1-a^2<Cs\) is \((Cs)^{(n-2)/2}\) for small \(s\). The density bound proves the stated sampled-plane estimate. Because \((n-2)/2>1\), this completes the fixed-dimensional assertion.

\Needspace{10\baselineskip}
\section*{Part III. Sections of proportional dimension}
\setcounter{section}{0}
\renewcommand{\theHsection}{III.\arabic{section}}
\renewcommand{\thesection}{III.\arabic{section}}

\begin{mainthm} Fix \(0<\gamma<1\). For all sufficiently large \(n\) there is an origin-symmetric, real-analytically bounded star body \(S_n\subset\mathbb R^n\) at relative symmetric-difference distance at least \(d_\gamma>0\) from every convex set, such that the linear span \(E\) of \(k=\lfloor\gamma n\rfloor\) independent uniform-in-volume samples satisfies
\[
             \Pr\{S_n\cap E\ \text{is not convex}\}\le C_\gamma e^{-c_\gamma n}.
\]
\end{mainthm}

Whenever the section by $E$ is convex, so are the sections by the
affine span of the samples and by the spans of their subsets. The
constants are not uniform as $\gamma\uparrow1$.

\section{A rescaled persistent waist}

Fix \(0<\kappa\le1\), chosen sufficiently small depending on \(\gamma\) below. Put \(\alpha_n=1/2+\kappa/\sqrt n\) and take the unit sublevel star body of
\[
 g_n(x)=|x|-\alpha_n x_1^2/|x|,\qquad g_n(0)=0.
\]
This is even with positive analytic radial function on the sphere. Write \(R_n(z)\) for the transverse radius at height \(z=x_1\). As in Section~I.3,
\[
 R_n(z)^2=\frac{1+\sqrt{1+4\alpha_n z^2}}2-(1-\alpha_n)z^2
\]
on \(|z|\le1/(1-\alpha_n)\), with empty slices outside. For \(u=n^{1/4}z\) put \(D_n(u)=R_n(n^{-1/4}u)^{n-1}\) (zero outside the height support). Taylor expansion on fixed \(u\)-compact sets gives
\[
 R_n(n^{-1/4}u)^2
 =1+\frac{2\kappa u^2-u^4/4}{n}+O_{\kappa,u}(n^{-3/2}),
 \qquad D_n(u)\longrightarrow F_\kappa(u):=e^{\kappa u^2-u^4/8}.
 \tag{III.1}
\]
The convergence is locally uniform. Moreover
\[
 R_n(z)^2=1+(2\alpha_n-1)z^2-
 \frac{4\alpha_n^2 z^4}{(1+\sqrt{1+4\alpha_n z^2})^2}.
\]
For large \(n\), \(\alpha_n\le3/5\) and the height support lies in \([-5/2,5/2]\). The last coefficient of \(z^4\) is bounded below there by an absolute positive constant. Thus \(\log R_n^2\le R_n^2-1\) yields \(D_n(u)\le e^{\kappa u^2-c u^4}\) on the whole support. This proves \(L^1\) convergence as well.

For every \(\kappa>0\), \(F_\kappa\) has strict maxima \(e^{2\kappa^2}>1\) at \(\pm2\sqrt\kappa\) and equals one at zero. Take a small \(\Delta>0\) and disjoint fixed intervals \(I_\pm\) about the maxima of common length \(l>0\), and \(J\) about zero of length \(j>0\), so \(I_-<J<I_+\), \(\min_{I_\pm}F_\kappa\ge1+3\Delta\) and \(\max_J F_\kappa\le1+\Delta\). For all large \(n\), the corresponding bounds for \(D_n\) are \(1+5\Delta/2\) and \(1+3\Delta/2\).

Write \(v_{n-1}=|B_2^{n-1}|\) and choose \(d=\min(l\Delta,j\Delta)/4>0\). If \(|C\triangle S_n|<d v_{n-1}n^{-1/4}\) for a compact convex \(C\), then on each physical height band \(n^{-1/4}I_\pm\) the average slice volume of \(C\) is at least \(v_{n-1}(1+9\Delta/4)\). Pick one slice in each band of volume at least \(v_{n-1}(1+2\Delta)\). Brunn–Minkowski implies the latter lower bound at every intermediate height, including \(n^{-1/4}J\), whose \(S_n\) slices have volumes at most \(v_{n-1}(1+3\Delta/2)\). This forces excess at least \(j\Delta v_{n-1}n^{-1/4}/2\), a contradiction. Finally \(|S_n|/(v_{n-1}n^{-1/4})=\int D_n\to\int F_\kappa\in(0,\infty)\), proving the relative distance with a positive constant depending on the fixed \(\kappa\).

\section{Sampling and Gram lower bound for any proportional fraction}

The direction of a uniform-volume point can be written \(t e_1+\sqrt{1-t^2}\,w\), with \(w\) independent and uniform on \(S^{n-2}\). The latitude \(t\) has density proportional to
\[
 R_{\perp,n}(t)^{n-3}(1-\alpha_n t^2)^{-3},\qquad
 R_{\perp,n}(t)^2=\frac{1-t^2}{(1-\alpha_n t^2)^2}.
\]
For \(v=t^2\) one has
\[
 R_{\perp,n}(t)^2-1
 =\frac{(2\alpha_n-1)v-\alpha_n^2 v^2}{(1-\alpha_n v)^2}
 \le C\kappa v/\sqrt n-v^2/4.
\]
Consequently for \(u=n^{1/4}t\) the unnormalized rescaled density is bounded by \(C e^{C u^2-c u^4}\), uniformly for \(0<\kappa\le1\) and large \(n\). Its integral is bounded below uniformly: on \(|u|\le1\) the exact expression gives \(R_{\perp,n}^2\ge1-C/n\). We obtain constants \(M,C,c>0\), independent of \(\kappa\), with
\[
 \mathbb E e^{\sqrt n t^2}\le M,\qquad
 \Pr\{|t|>1/2\}\le C e^{-cn}.
 \tag{III.2}
\]
The second uses the quartic tail at \(|u|>n^{1/4}/2\).

For \(k=\lfloor\gamma n\rfloor\), the Gram matrix of the independent transverse directions \(w_i\) has minimum eigenvalue at least \(\lambda_\gamma>0\) except with probability \(O_\gamma(e^{-c_\gamma n})\). Here is an elementary bound sufficient for every fixed \(\gamma<1\). Normalize the columns of an \((n-1)\times k\) independent standard Gaussian matrix \(G\). A \(1/4\)-net of the unit sphere in \(\mathbb R^k\), of size at most \(9^k\), and Gaussian norm tails give \(\|G\|\le L\sqrt{n-1}\) except with exponentially small probability, for a large absolute \(L\). On this event a unit vector mapped to length less than \(\tau\sqrt{n-1}\) would give, in a \(\tau/(2L)\)-net of size \((C_L/\tau)^k\), a vector mapped to length at most \(3\tau\sqrt{n-1}/2\). For a fixed net vector the probability is at most \((C\tau)^{n-1}\) by maximum Gaussian density times the volume of that ball. For some \(\gamma'<1\) one has \(k\le\gamma'(n-1)\) for large \(n\); choosing a small fixed \(\tau\) depending on \(\gamma'\) makes the net union bound exponentially small. Column lengths are at most \(L\sqrt{n-1}\), so the normalized Gram minimum is at least \(\lambda_\gamma=(\tau/L)^2\).

With all \(|t_i|\le1/2\), put \(B=\sum_i t_i^2/(1-t_i^2)\le(4/3)\sum_i t_i^2\). Equation (III.2), independence and exponential Markov give
\[
 \Pr\left\{\sum_i\sqrt n\,t_i^2>\frac{3\lambda_\gamma n}{8\kappa}\right\}
 \le \exp\!\left(-\frac{3\lambda_\gamma n}{8\kappa}+k\log M\right).
\]
Choose \(0<\kappa\le1\) sufficiently small that this is exponentially small (e.g. \(3\lambda_\gamma/(8\kappa)\ge1+\log M\)). Including the maximum-latitude event, with exponentially high probability \(B\le\lambda_\gamma\sqrt n/(2\kappa)\) and the Gram lower bound holds.

\section{Convexity on the whole sampled span}

For any combination of the sampled directions, the squared axial component is at most \(B\sum_i b_i^2(1-t_i^2)\) by weighted Cauchy–Schwarz, and its squared transverse norm is at least \(\lambda_\gamma\sum_i b_i^2(1-t_i^2)\). Thus for their span \(E\),
\[
 a^2=|P_Ee_1|^2
 \le\frac{B}{B+\lambda_\gamma}
 \le\frac1{1+2\kappa/\sqrt n}=\frac1{2\alpha_n}.
\]
Each two-plane inside \(E\) has squared axial projection at most \(a^2\). The circle Hessian calculation in Section~I.1 (valid for every \(\alpha_n\)) makes the gauge convex on every such two-plane, hence on \(E\) itself: any two points and their segment lie in a linear subspace of dimension at most two. This proves the probability assertion.

\Needspace{10\baselineskip}
\section*{Part IV. The transition in the sampled span}
\setcounter{section}{0}
\renewcommand{\theHsection}{IV.\arabic{section}}
\renewcommand{\thesection}{IV.\arabic{section}}

We now vary the parameter of the preceding construction with the dimension. For \(n\) large, \(0<\kappa_n\le1\), set
\[
 \alpha_n=\tfrac12+\kappa_n/\sqrt n,\qquad
 K_n=\{x: |x|-\alpha_n x_1^2/|x|\le1\},
\]
including the origin. Draw \(k=k_n\to\infty\) independent points uniformly in volume from \(K_n\), let \(E_n\) be their linear span, and put \(d=n-k\ge3\). Define
\[
 M(\kappa)=
 \frac{\int_{\mathbb R}u^2e^{\kappa u^2-u^4/8}\,du}
      {\int_{\mathbb R}e^{\kappa u^2-u^4/8}\,du},
 \qquad M(0)=\sqrt8\,\Gamma(3/4)/\Gamma(1/4).
\]
\begin{mainthm} The probability that \(K_n\cap E_n\) is convex satisfies the following.

\begin{enumerate}
\item If \(k/n\to\gamma\in(0,1)\) and \(\kappa_n\to\kappa\in(0,1]\), the probability tends to one for \(\gamma<1/(1+2\kappa M(\kappa))\), and to zero for \(\gamma>1/(1+2\kappa M(\kappa))\).
\item If \(d\to\infty\) and \(d=o(n)\), take \(\kappa_n=\lambda d/n\) for fixed \(\lambda>0\). The probability tends to one for \(2\lambda M(0)<1\), and to zero for \(2\lambda M(0)>1\). The relative volume distance to the nearest convex set is \(\Theta_\lambda((d/n)^{5/2})\).
\item If \(d\ge3\) is fixed, take \(\kappa_n=\lambda/n\). The probability tends to \(\mathbb P(\chi_d^2\ge2\lambda M(0))\). The relative volume distance to the nearest convex set is \(\Theta_\lambda(n^{-5/2})\).
\end{enumerate}

\end{mainthm}
There is no assertion at the equality thresholds in 1–2, or for \(d=1,2\). In particular the near-full-dimensional regimes do not give fixed positive volume-distance counterexamples.

\section{The inverse Gram statistic and its Gaussian comparison}

A uniform-volume sample has direction \(t e_1+\sqrt{1-t^2}\,w\), with \(w\) independent uniform on \(S^{n-2}\). The angular latitude density is proportional to
\[
 R_\perp(t)^{n-3}(1-\alpha_n t^2)^{-3},\qquad
 R_\perp(t)^2=(1-t^2)/(1-\alpha_n t^2)^2 .
\tag{IV.1}
\]
Write \(m=n-1\), let \(W\) be the \(m\times k\) matrix of the independent transverse columns \(w_i\), put \(A=(W^\mathsf T W)^{-1}\), and \(h_i=t_i/\sqrt{1-t_i^2}\). Almost surely \(W\) has full column rank. The section plane \(E_n\) is the graph over \(\operatorname{span} W\) of the functional \(Wb\mapsto h^\mathsf T b\), of squared norm \(Q=h^\mathsf T A h\). Hence \(|P_{E_n}e_1|^2=Q/(1+Q)\), by maximizing the ratio of squared axial component to squared whole length along the graph.

For a two-plane whose squared axial projection is \(a^2\), the gauge on its unit circle has tangent Hessian \(1-2\alpha_n a^2+3\alpha_n t^2\), with latitude \(t=a\cos\theta\). This follows from \(g(\theta)=1-\alpha_n a^2\cos^2\theta\) and the planar test \(g+g''\ge0\) for a degree-one homogeneous gauge. Thus the whole section is convex if and only if
\[
 Q\le\frac{\sqrt n}{2\kappa_n}.
\tag{IV.2}
\]
For sufficiency apply the circle test to all two-planes in \(E_n\). For necessity when \(k\ge2\) and (IV.2) fails, choose the two-plane spanned by \(P_{E_n}e_1\) and a perpendicular vector in \(E_n\); its Hessian at latitude zero is negative. The restricted gauge is the Minkowski functional of the section, so failure of gauge convexity means failure of section convexity.

Introduce independent chi radii \(D_i\sim\chi_m\), independent of \(W,h\). Then \(G=W\operatorname{diag}(D_i)\) has independent standard Gaussian entries and is independent of \(h\). With \(h'_i=\sqrt m\,h_i/D_i\), one has
\[
 Q'=(h')^\mathsf T A h'=m h^\mathsf T(G^\mathsf T G)^{-1}h,
 \qquad Q'\mid h\ \stackrel{\rm law}{=}\ m\|h\|^2/\chi^2_d .
\tag{IV.3}
\]
The law follows by right orthogonal invariance to rotate \(h\) to the first column coordinate; then the Schur complement residual is the squared Gaussian length orthogonal to the other \(k-1\) columns, of dimension \(m-k+1=d\).

The normalization does not cost a condition number. Put \(N_0=(h'-h)^\mathsf T A(h'-h)\). Conditional on \(W,h\),
\[
 \mathbb E_D N_0=\operatorname{Var}(\sqrt m/D_i)\sum_i A_{ii}h_i^2+
      (\mathbb E[\sqrt m/D_i]-1)^2 Q .
\]
Both coefficients are \(O(1/m)\). Indeed, putting \(X=D_i^2\sim\chi_m^2\), for \(m>2\) we have
\[
 \mathbb E[(\sqrt m/D_i-1)^2]\le\frac1m\mathbb E[(m-X)^2/X]
 =m\mathbb E[X^{-1}]-1=\frac{2}{m-2},
\]
using \(\mathbb E X=m\) and \(\mathbb E X^{-1}=1/(m-2)\). Here the inequality follows from \((\sqrt m+D_i)^2\ge m\). This controls both the variance and squared bias of \(\sqrt m/D_i\). By latitude sign symmetry and independence,
\(\mathbb E Q=\mathbb E\sum_i A_{ii}h_i^2=k\,\mathbb E h_i^2\,\mathbb E A_{ii}\).
Here \(A_{ii}\) is the inverse squared residual of \(w_i\) against the other columns. The residual squared has beta law \(\mathrm{Beta}(d/2,(k-1)/2)\) by spherical rotation invariance, so \(\mathbb E A_{ii}=(m-2)/(d-2)\). The latitude estimate below gives \(\mathbb E h_i^2=O(n^{-1/2})\). Consequently \(\mathbb E Q=O(k\sqrt n/d)\), \(\mathbb E N_0=O(k/(d\sqrt n))\) uniformly for \(d\ge3\). The \(A\)-norm Cauchy–Schwarz inequality now gives
\[
 \mathbb E|Q-Q'|\le2\sqrt{\mathbb E Q\,\mathbb E N_0}+\mathbb E N_0
                         =o(k\sqrt n/d).
\tag{IV.4}
\]

\section{Latitude moments and the detection threshold}

From (IV.1) and the identity
\[
 R_\perp(t)^2-1=\frac{(2\alpha_n-1)t^2-\alpha_n^2 t^4}
                         {(1-\alpha_n t^2)^2},
\]
on rescaling \(t=n^{-1/4}u\) the unnormalized density converges locally uniformly to \(e^{\kappa u^2-u^4/8}\) when \(\kappa_n\to\kappa\). Its uniform upper envelope is \(C e^{C u^2-c u^4}\), and its rescaled integral is bounded below by testing \(|u|\le1\). For the second and fourth moments of \(n^{1/4}h_i\), use this envelope times powers of \(|u|\) on \(|t|\le1/2\). On \(|t|>1/2\), factor \(R_\perp^4=(1-t^2)^2/(1-\alpha_n t^2)^4\) out of the density, canceling the worst denominator from \(h_i^4\); the remaining power \(R_\perp^{n-7}\) is exponentially small there. Polynomial rescaling factors are harmless. Thus the second and fourth moments converge to the corresponding moments of the limit density. Independence and Chebyshev imply \(\|h\|^2/(k/\sqrt n)\to M(\kappa)\) in probability.

For \(d\to\infty\), (IV.3)–(IV.4) and \(\chi_d^2/d\to1\) show \(Q/(k\sqrt n/d)\to M(\kappa)\) in probability. Divide (IV.2) by that same scale: the threshold is \(d/(2\kappa_n k)\), tending to \((1-\gamma)/(2\kappa\gamma)\) in 1 and \(1/(2\lambda)\) in 2. In fixed \(d\), the normalized \(Q\) converges in law to \(d M(0)/\chi^2_d\), while the threshold tends to \(d/(2\lambda)\). This law is continuous, proving 3.

\section{Relative volume distance in the shrinking-waist regime}

Here \(\kappa_n\to0\). The section at height \(z=x_1\) is a transverse Euclidean ball of squared radius
\[
 R_n(z)^2=1+(2\alpha_n-1)z^2-
         \frac{4\alpha_n^2 z^4}{(1+\sqrt{1+4\alpha_n z^2})^2}
 \quad (|z|\le 1/(1-\alpha_n)).
\]
Write \(u=n^{1/4}z\), \(D_n(u)=R_n(n^{-1/4}u)^{n-1}\), zero off the support. Its integral tends to \(\int e^{-u^4/8}\,du\) by the exact quadratic/quartic formula and the uniform envelope \(e^{C u^2-cu^4}\). Putting \(u=\sqrt{\kappa_n}v\) gives more precisely
\[
 D_n(\sqrt{\kappa_n}v)
   =1+\kappa_n^2(v^2-v^4/8)+o(\kappa_n^2)
\tag{IV.5}
\]
uniformly on compact \(v\)-sets: the exact quadratic and quartic terms of \(R_n^2\) both have scale \(\kappa_n^2/n\), and the quartic coefficient tends to \(1/4\). This proves the required relative expansion even when \(\kappa_n=\lambda/n\).

For the lower bound choose fixed \(v\)-bands about \(\pm2\) where the polynomial in (IV.5) exceeds \(7/4\), and about zero where it is at most \(1/4\). The two outer bands in \(u\) then have length comparable to \(\sqrt{\kappa_n}\) and normalized slice volume at least \(1+\tfrac32\kappa_n^2\), while the central band has normalized volume at most \(1+\tfrac12\kappa_n^2\). Normalize all physical slice volumes by \(|B_2^{n-1}|\). If a convex competitor differed in physical volume by less than a sufficiently small constant times \(|B_2^{n-1}| n^{-1/4}\kappa_n^{5/2}\), average its slice volumes in each outer band to select two individual slices at least \(1+\kappa_n^2\) in normalized volume. Brunn–Minkowski makes every intermediate slice at least that large, even in dimension \(n-1\) (use the minimum of the two volume roots). The central band already forces an excess of order \(|B_2^{n-1}|n^{-1/4}\kappa_n^{5/2}\), a contradiction. Lower-dimensional competitors have zero volume, and full-dimensional unbounded convex competitors have infinite volume, so these cause no exception.

For the upper bound the positive maximum of \(R_n\) occurs at
\(z_*^2=(2\alpha_n-1)/[4\alpha_n(1-\alpha_n)^2]\), hence \(n^{1/4}z_*=(2+o(1))\sqrt{\kappa_n}\). Replace the radius by \(R_n(z_*)\) between \(-z_*,z_*\), leaving it unchanged on the rest of its original height domain. On the outside pieces,
\[
 (R_n^2)''=2\alpha_n/(1+4\alpha_n z^2)^{3/2}-2(1-\alpha_n)\le0
 \quad (|z|\ge z_*),
\]
and the outer first derivatives vanish at the joins, so the new radius is concave on the full height domain. The resulting body of ball fibers is convex. Its added volume is \(O(|B_2^{n-1}|n^{-1/4}\kappa_n^{5/2})\) by (IV.5) on the filling band. Finally \(|K_n|=|B_2^{n-1}|n^{-1/4}\int D_n\), proving the stated relative \(\Theta(\kappa_n^{5/2})\) bounds.

\Needspace{10\baselineskip}
\section*{Declarations}
\declaration{Formal verification and availability}
The Lean proofs cover Parts I and II and the limits and distance
estimates of Part IV. For Part III they prove the existence theorem
with a different analytic body, a polynomial perturbation of the ball,
and a failure bound of $2^{-n}$. The estimate for the particular
hourglass in Sections III.2 and III.3 is not formalized. The limits in Part IV do not assert behaviour at the two equality thresholds or in codimension one or two.
The \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/formalization/S0006-SCOPE.md}{formalization notes}
in the \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/results/discrete-geometry-and-tilings/s0006-rademacher-vempala-sections/PROOF.md}{archived version}~\cite{Archive}
describe the formal results. The accompanying package contains 107 Lean source files.

\kiwideclarations{Archive}{the theorems}{OpenAI's GPT-6.3 Astra drafted and revised the manuscript. Anthropic's Claude reviewed three successive drafts.}

\end{document}